\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs}
\usepackage[a4paper,textwidth=148mm,textheight=233mm,centering]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem*{example}{Example}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\units}[1]{(\mathbb Z/#1\mathbb Z)^\times}
\newcommand{\one}{\mathbf{1}}
\newcommand{\av}{\mathbb E}
\newcommand{\odd}{\mathbb N_{\mathrm{odd}}}
\DeclareMathOperator{\cond}{cond}
\title[Multiplicative structure under translation by two]%
{Multiplicative structure under translation by two}
\author{Yuhui Yao}
\dedicatory{December 2026}
\hypersetup{
  pdfauthor={Yuhui Yao},
  pdfsubject={Number theory},
  pdfkeywords={Multiplicative convolution, Jacobi sums, completely multiplicative functions, periodicity},
  pdftitle={Multiplicative structure under translation by two}}
\begin{document}

\begin{abstract}
For every odd modulus $q\ge3$, we determine the sharp $L^2$ bound
for the correlation of two multiplicative convolutions at $x$ and
$x-2$ after removal of the principal term. Relative to the
density of admissible residues, the optimal constant is $1$ if
$3\mid q$ and $\sqrt p/(p-2)$ otherwise, where $p$ is the least
prime divisor of $q$. For completely multiplicative functions
$f,g$ on the positive odd integers with values in an abelian group,
we give an elementary proof that the identity $f(x)=C g(x-2)$ for
all sufficiently large odd $x$ forces both functions to factor
through the units modulo $8$. For $Y\ge16$, the identity on the odd
integers in $[Y/4,(21Y)^2]$ already forces $f(y+8)=f(y)$ for every
odd $y$ in $[Y,2Y]$.
\end{abstract}
\maketitle

\section{Introduction}

Two factorizations $rs=x$ and $dt=x-2$ give the equation $rs-dt=2$.
How much multiplicative structure can the two sides share?
We consider an average over a complete residue system and an exact
identity on the odd integers. The two questions lead to different
exceptional primes.

\subsection*{Correlation modulo an odd integer}
Fix an odd integer $q\ge3$ and put $G_q=\units{q}$. Use probability
measure on $G_q$ for means $m(a)$, norms $\|a\|_2$ and convolution,
so that for $a,b:G_q\to\mathbb C$,
\[
  (a*b)(x)=\av_{r\in G_q} a(r)b(xr^{-1}) \qquad (x\in G_q).
\]
Extend functions on $G_q$ by zero to the other residues. The density
of residues for which both $x$ and $x-2$ are units is
$\beta_q=\prod_{p\mid q}(1-2/p)$. For $A=a*b$ and $B=c*d$ write
\begin{equation}\label{eq:error}
  \mathcal E_q=\frac1q\sum_{x\bmod q} A(x)\overline{B(x-2)}
              -\beta_q\,m(a)m(b)\overline{m(c)m(d)}.
\end{equation}

\begin{theorem}\label{thm:best}
Let $p_0$ be the least prime divisor of $q$. The best constant $C_q$
in the inequality
\[
  |\mathcal E_q|\le C_q\|a\|_2\|b\|_2\|c\|_2\|d\|_2
\]
satisfies
\[
 \frac{C_q}{\beta_q}=
 \begin{cases}
  1,& p_0=3,\\[2pt]
  \sqrt{p_0}/(p_0-2),&p_0\ge5.
 \end{cases}
\]
Equality is attained by taking all four functions to be characters.
\end{theorem}

Modulo $3$, the two unit conditions leave only $x\equiv1$.
A nonprincipal character modulo $3$ is constant on this set.
For $p\ge5$, the sharp constant $C_{p^k}=p^{-1/2}$ is the same at
every power of $p$. Characters induced from $p$ attain it, and a
calculation with Jacobi sums explains the gain at higher conductors.

\newpage
\subsection*{Exact agreement on the odd integers}
Let $\odd$ denote the monoid of positive odd integers and let $H$ be
an abelian group written multiplicatively. A completely multiplicative
function $\odd\to H$ is a monoid homomorphism.

\begin{theorem}\label{thm:odd}
Let $f,g:\odd\to H$ be completely multiplicative and $C\in H$.
Suppose that
\begin{equation}\label{eq:shift}
                         f(x)=C g(x-2)
\end{equation}
for every sufficiently large odd $x$. There is a unique homomorphism
$\chi:\units{8}\to H$ such that, for every $n\in\odd$,
\begin{equation}\label{eq:form}
       f(n)=\chi(n),\qquad g(n)=\chi(2-n),\qquad C=\chi(3).
\end{equation}
The arguments of $\chi$ are read modulo $8$. Conversely, every such
$\chi$ gives a solution for all odd $x\ge3$.
\end{theorem}

The classification on a tail also follows from the work of Elliott
and Kish on ratios of linear forms \cite{EK,EK2}. We explain the
specialization at the end of Section~\ref{sec:period}. Our proof works
directly in $H$ and uses only finitely many instances of
\eqref{eq:shift} to establish a local period. The key identity
compares dilations about $0$ and $2$. Applying the two dilations
in opposite orders produces a difference divisible by $8$.
Lemma~\ref{lem:window} shows how to realize the period $8$ itself
using arguments of at most quadratic size.

\section{The sharp correlation bound}\label{sec:jacobi}

\subsection*{Reduction to characters}
For characters $\chi,\psi$ of $G_q$, including the principal
character $\one$, define
\[
 J_q(\chi,\psi)=\frac1q\sum_{x\bmod q}\chi(x)\overline{\psi(x-2)}.
\]
With $\widehat a(\chi)=\av_{x\in G_q}a(x)\overline{\chi(x)}$ we have
$\widehat A(\chi)=\widehat a(\chi)\widehat b(\chi)$.
Since $J_q(\one,\one)=\beta_q$, Fourier inversion gives
\begin{equation}\label{eq:expand}
 \mathcal E_q=
 \sum_{(\chi,\psi)\ne(\one,\one)}
 \widehat A(\chi)\overline{\widehat B(\psi)}J_q(\chi,\psi).
\end{equation}
By Cauchy--Schwarz and Parseval,
$\sum_\chi|\widehat A(\chi)|\le\|a\|_2\|b\|_2$, and likewise for $B$.
Conversely, taking $a=b=\chi$ and $c=d=\psi$ isolates the
corresponding term in \eqref{eq:expand}. Thus
\begin{equation}\label{eq:max}
 C_q=\max_{(\chi,\psi)\ne(\one,\one)}|J_q(\chi,\psi)|.
\end{equation}

\subsection*{The local calculation}
The substitution $x=2u$ identifies $qJ_q(\chi,\psi)$ with the
ordinary Jacobi sum of $\chi$ and $\overline\psi$ multiplied by
$\chi(2)\overline{\psi(-2)}$. We include the short calculation to
keep track of characters of unequal conductors. For the classical
formulas see \cite[Sections 2--3]{Conrad} and
\cite[Theorem 2.2, (24)--(25)]{OPP}.

\begin{lemma}\label{lem:local}
Let $p$ be an odd prime and $k\ge1$. For characters $\chi,\psi$
modulo $p^k$, write
$p^e=\operatorname{lcm}(\cond\chi,\cond\psi)$, so that $e=0$ for
the principal pair. Then
\[
 |J_{p^k}(\chi,\psi)|=
 \begin{cases}
  1-2/p,& e=0,\\
  p^{-e/2},& e\ge1\ \text{and }\chi,\psi,\overline\chi\psi
                        \text{ all have conductor }p^e,\\
  p^{-1},& e=1\ \text{and one of the three is principal},\\
  0,& \text{otherwise}.
 \end{cases}
\]
\end{lemma}

\newpage
\begin{proof}[Proof of Lemma~\ref{lem:local}]
The principal pair gives the density of admissible residues. If $e\ge1$, lifting
from $m=p^e$ to $p^k$ leaves the normalized sum unchanged. At least
one of the two characters is primitive modulo $m$. Put
\[
 e_m(u)=\exp(2\pi i u/m),\qquad
 T_\xi(a)=\sum_{x\bmod m}\xi(x)e_m(ax).
\]
For every unit $a$, substitution gives
$T_\xi(a)=\overline{\xi(a)}T_\xi(1)$. For primitive $\xi$ and
$p\mid a$, multiply $x$ by a unit congruent to $1$ modulo $p^{e-1}$
on which $\xi$ is nontrivial. The additive phase is unchanged,
so $T_\xi(a)=0$. Parseval now gives $|T_\xi(1)|=\sqrt m$.
For imprimitive $\xi$ with $e\ge2$, the lifts of each residue modulo
$p^{e-1}$ cancel in $T_\xi(1)$. When $e=1$ the only imprimitive
character is principal and $T_{\one}(1)=-1$.

Additive orthogonality enforces the shift by $2$ in the first
line below. Since at least one character is primitive, the
nonunit frequencies vanish, giving the second line.
\begin{align*}
 mJ_m(\chi,\psi)
 &=\frac1m\sum_{a\bmod m} T_\chi(a)\overline{T_\psi(a)}e_m(-2a)\\
 &=\frac{T_\chi(1)\overline{T_\psi(1)}}m\,T_{\overline\chi\psi}(-2).
\end{align*}
Since $-2$ is a unit, the magnitude of $J_m$ is the product
of the three Gauss sum magnitudes divided by $m^2$. If all three
characters are primitive this is $m^{-1/2}$. For $e\ge2$ any
imprimitive factor makes the product zero. For $e=1$ at most one
of the three can be principal, and in that case the product has
magnitude $\sqrt p\cdot\sqrt p\cdot1=p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:best}]
Write $\chi_p,\psi_p$ for the components of the two characters
at $p^k\parallel q$. The Chinese remainder theorem gives
\[
  \frac{|J_q(\chi,\psi)|}{\beta_q}
   =\prod_{p^k\parallel q}
      \frac{|J_{p^k}(\chi_p,\psi_p)|}{1-2/p}.
\]
Relative to the principal pair, the largest local magnitude for
a pair other than $(\one,\one)$ is
\[
 \rho(p)=
 \begin{cases}
  1,&p=3,\\
  \sqrt p/(p-2),&p\ge5.
 \end{cases}
\]
Indeed, for $p\ge5$ two distinct nonprincipal characters modulo $p$
give magnitude $p^{-1/2}$. For $p=3$ there is just one nonprincipal
character modulo $3$. Pairing it with the principal character gives
$1/3$. Lemma~\ref{lem:local} shows that higher conductors give
no larger value. When $9\mid q$, the same maximum at $3$ is also attained if
$\chi_3$, $\psi_3$ and $\overline{\chi_3}\psi_3$ all have conductor $9$.

Each $\rho(p)$ is at most one and $\sqrt p/(p-2)$ decreases for
$p\ge5$. The maximum in \eqref{eq:max} is therefore attained by using
a maximizing pair at $p_0$ and the principal pair at all other
primes. This gives $C_q=\beta_q\rho(p_0)$.
\end{proof}

\begin{corollary}\label{cor:conductors}
For any two characters modulo $q$ put
$Q=\operatorname{lcm}(\cond\chi,\cond\psi)$. Then
\[
 |J_q(\chi,\psi)|\le Q^{-1/2}
   \prod_{\substack{p\mid q\\p\nmid Q}}(1-2/p).
\]
Equality holds precisely when
$\cond\chi=\cond\psi=\cond(\overline\chi\psi)=Q$.
\end{corollary}
\begin{proof}
For $p\mid Q$ the local bound $p^{-v_p(Q)/2}$ is attained exactly
when all three local conductors equal $p^{v_p(Q)}$. For $p\nmid Q$
the local pair is principal. Multiply over $p\mid q$.
\end{proof}

\newpage
\section{How the period eight arises}\label{sec:period}

There are two natural dilations of the argument of $f$. Multiplication
by $a$ acts about $0$, while multiplication by $b$ in the argument
of $g$ acts about $2$. Write
\[
 M_a(v)=av,\qquad B_b(v)=2+b(v-2).
\]
For positive odd $a,b$, changing the order of the two dilations
changes the argument by
\begin{equation}\label{eq:commute}
 B_b(av)-aB_b(v)=2(a-1)(b-1),
\end{equation}
a multiple of $8$. Whenever \eqref{eq:shift} holds at $v$ and
$B_b(v)$, we have
\[
 f(B_b(v))=C g\bigl(b(v-2)\bigr)=g(b)f(v).
\]
If \eqref{eq:shift} also holds at $av$ and $B_b(av)$, then
\begin{equation}\label{eq:transport}
 f(B_b(av))=g(b)f(av)=f(a)g(b)f(v)=f(aB_b(v)).
\end{equation}
The difference in \eqref{eq:commute} can be large. We will arrange
for the two arguments in \eqref{eq:transport} to have a common
factor whose cancellation leaves a step of just $8$ or $16$.

\begin{lemma}\label{lem:window}
Let $f,g:\odd\to H$ be completely multiplicative and $C\in H$.
For $Y\ge16$, suppose \eqref{eq:shift} holds at every odd integer in
$[Y/4,(21Y)^2]$. Then $f(y+8)=f(y)$ for every odd $y\in[Y,2Y]$.
\end{lemma}

\begin{proof}
First take a positive integer $u\equiv7\pmod8$. We seek positive odd integers $a,b,v,c$
such that
\begin{equation}\label{eq:target}
 aB_b(v)=cu,\qquad B_b(av)=c(u+8k),\qquad k\in\{1,2\}.
\end{equation}
By \eqref{eq:commute} this requires $(a-1)(b-1)=4kc$.
For example, setting $a=3$, $k=1$ and $c=3v$ gives $b=6v+1$.
Then $u=B_b(v)/v=b-12$, which works for $u\equiv1\pmod3$.
Keeping one of $a,b$ equal to $3$ ensures that the four arguments
grow at most quadratically in $u$. The following choices cover
all three residue classes.
\begingroup
\setlength{\arraycolsep}{8pt}
\renewcommand{\arraystretch}{1.23}
\[
\begin{array}{c@{\qquad}ccccc}
 \toprule
 u\bmod3 & a & b & v & c & k\\
 \midrule
 1 & 3 & u+12 & (u+11)/6 & 3v & 1\\
 2 & u & 3 & (u+7)/6 & (u-1)/2 & 1\\
 0 & 3 & (u+24)/3 & (u+21)/12 & v & 2\\
 \bottomrule
\end{array}
\]
\endgroup
\noindent
The row conditions amount to $u\equiv7,23,15\pmod{24}$, respectively.
In particular $a,b,v,c$ are odd integers. In the three rows $B_b(v)$
equals $uv$, $(u-1)/2$ and $uv/3$, respectively. This verifies the
first equality in \eqref{eq:target}, and \eqref{eq:commute} gives
the second. By \eqref{eq:transport}, cancelling $f(c)$ now gives
$f(u+8k)=f(u)$ whenever the four evaluations are available.

For $x\equiv7\pmod8$ the first two rows give $f(x+8)=f(x)$ directly
when $3\nmid x$. If $3\mid x$, use the last row at $x$ and the
second row at $x+8$. Together they give
\[
                      f(x)=f(x+16)=f(x+8).
\]

Finally, given an odd $y\in[Y,2Y]$, choose $r\in\{3,5,7,9\}$ with
$ry\equiv7\pmod8$. Such an $r$ exists because these four choices
represent all units modulo $8$. Apply the preceding argument at
$x=ry+8j$ for $0\le j<r$. To check the range, observe that
$3Y\le x\le18Y+64$. Every row used has $u=x$ or $u=x+8$, with
$u+8k\le x+16$. Thus
\[
  v\ge u/12\ge Y/4,\qquad c\le (u+11)/2\le12Y,\qquad
  u+8k\le23Y.
\]
Since $B_b(w)\ge w$ for $w\ge2$, all four arguments
$v,av,B_b(v),B_b(av)$ lie between $v$ and $c(u+8k)\le(21Y)^2$.
Chaining the $r$ equalities yields $f(r(y+8))=f(ry)$. Cancelling
$f(r)$ proves the claim.
\end{proof}

\newpage
\begin{proof}[Proof of Theorem~\ref{thm:odd}]
The lemma gives $f(y+8)=f(y)$ for every sufficiently large odd $y$.
For any $n\in\odd$, take a large odd multiplier $a$ and apply this
period $a$ times starting at $an$. Cancelling $f(a)$ from
$f(a(n+8))=f(an)$ extends the period to every positive odd integer.
Consequently $f$ induces a unique homomorphism $\chi$ modulo $8$.

For large odd $m$, \eqref{eq:shift} gives $g(m)=C^{-1}\chi(m+2)$.
Choose such an $m\equiv1\pmod8$. Then $g(m^2)=g(m)=g(m)^2$,
so $g(m)=1_H$ and $C=\chi(3)$. Since $3(2-m)\equiv m+2\pmod8$
for odd $m$, it follows that $g(m)=\chi(2-m)$ on the tail.
For any $n\in\odd$, apply this formula to $an$ and $a$ with $a$
large and $a\equiv1\pmod8$. This proves \eqref{eq:form}.

Conversely, the identity
\[
  (2-m)(2-n)-(2-mn)=2(1-m)(1-n)\equiv0\pmod8
\]
shows that $g$ in \eqref{eq:form} is completely multiplicative.
The congruence $3(4-x)\equiv x\pmod8$ for odd $x$ gives
\eqref{eq:shift} for every odd $x\ge3$.
\end{proof}

\begin{example}
The modulus $8$ is necessary. The character
$\chi(n)=(-1)^{(n^2-1)/8}$ takes opposite values at $1$ and $5$.
\end{example}

\subsection*{Relation to ratios of linear forms}

A single dilation suffices if we use Elliott and Kish's theorem
\cite[Theorem 2]{EK} with their sharpened modulus
\cite[pp.~1--3 of the preprint]{EK2}.

Compose $f,g$ with any homomorphism $H\to\mathbb S^1$ to obtain
$F,G$. Extend $F$ completely multiplicatively by $F(2)=1$.
Taking $b=3$ in the dilation about $2$ gives
$F(3x-4)=G(3)F(x)$ for large odd $x$. With $x=2n+1$, this reads
\[
                    \frac{F(6n-1)}{F(2n+1)}=G(3).
\]
The two linear forms are primitive and their determinant is
$\Delta_1=6\cdot1-2\cdot(-1)=8$.
Thus the modulus $6|\Delta_1|$ in \cite{EK2} is $48$.
It follows that $F$ agrees with a Dirichlet character modulo $48$ on integers
coprime to $6$. Since $3x-4$ is coprime to $6$ for odd $x$, the
arguments $3x-4$ and $3(x+16)-4$ lie in the same unit class
modulo $48$. Cancelling $G(3)$ gives period $16$ on the tail.
As above,
multiplicativity extends the period to all odd integers.

Modulo $16$, the ratio $(3x-4)/x$ takes the values $15$ and $7$
at $x\equiv1$ and $3$, respectively. The induced character has
equal values at $15$ and $7$, hence is trivial at $15/7\equiv9$.
As $\{1,9\}$ is the kernel of reduction from the units modulo $16$
to the units modulo $8$, the character factors modulo $8$.
Circle-valued characters separate points of a discrete abelian
group, so $f$ itself has period $8$. The formulas for $g$ and $C$
follow as in the proof of Theorem~\ref{thm:odd}.

\section*{Provenance}
OpenAI Codex was used to review the proofs independently, to check
the literature for prior results and missing citations, and to
revise the abstract, introduction and mathematical exposition,
including the construction in Lemma~\ref{lem:window}.


\begin{thebibliography}{9}
\bibitem{Conrad}
K. Conrad,
\href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/Gauss-Jacobi-sums.pdf}{\textit{Gauss and Jacobi sums on finite fields and $\mathbb Z/m\mathbb Z$}},
expository notes, Sections~2--3.

\bibitem{EK}
P.~D.~T.~A. Elliott and J. Kish,
\href{https://doi.org/10.1112/S0025579317000304}{\textit{Harmonic analysis on the positive rationals.
Determination of the group generated by the ratios $(an+b)/(An+B)$}},
Mathematika \textbf{63} (2017), 919--943.

\bibitem{EK2}
P.~D.~T.~A. Elliott and J. Kish,
\href{https://doi.org/10.1007/s11139-021-00488-7}{\textit{Harmonic analysis on the positive rationals:
computation of character sums}},
Ramanujan J. \textbf{61} (2023), 237--250.
\href{https://arxiv.org/abs/1906.10060v2}{arXiv:1906.10060v2}.

\bibitem{OPP}
M. Ostergaard, V. Pigno and C. Pinner,
\href{https://doi.org/10.5556/j.tkjm.48.2017.1866}{\textit{Evaluating prime power Gauss and Jacobi sums}},
Tamkang J. Math. \textbf{48} (2017), 227--240.
\end{thebibliography}
\end{document}